\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=440pt,textheight=642pt,centering]{geometry}
\usepackage{amsmath,amssymb,mathtools,bm,booktabs,tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage[unicode,bookmarksnumbered,hidelinks]{hyperref}
\hypersetup{pdftitle={Delayed Bell nonlocality and high Schmidt rank in every tensor power},pdfauthor={Mingchang Liu}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\SR}{SR}
\DeclareMathOperator{\SN}{SN}
\DeclareMathOperator{\Sep}{Sep}

\newcommand{\C}{\mathbb C}

\newcommand{\E}{\mathbb E}

\newcommand{\sminr}{\operatorname{minrank}}
\newcommand{\dist}{\operatorname{dist}}
\begin{document}
\title[Delayed Bell nonlocality and Schmidt rank]{Delayed Bell nonlocality and high Schmidt rank\\ in every tensor power}
\author{Mingchang Liu}
\email{mliu416@gatech.edu}
\date{}
\subjclass[2020]{Primary 81P45, 81P40. Secondary 15A69}
\keywords{Bell nonlocality, Schmidt number, positive partial transpose, tensor powers, quantum steering}
\begin{abstract}
In each fixed local dimension \(D\ge4\) we construct bipartite states
with positive partial transpose whose first Bell violation requires
arbitrarily many copies. Put \(K=D+1-\lceil\sqrt{2D-1}\rceil\).
The least Schmidt rank of a nonzero vector in the support of the
\(m\)-th tensor power is exactly \(K^m\). The same Bell correlations
can be obtained from the partial transpose, whose Schmidt number is
two on one copy and at most \(2^m\) on \(m\) copies. For \(D\ge5\)
this is strictly below \(K^m\). If the Hilbert--Schmidt distance
to separability is \(\delta\), the first violation requires between
\(c/\delta\) and \(C\log(1/\delta)/\delta\) copies. The distance to
states of Schmidt number below \(K\) is also of order \(\delta\).
The lower bound on the copy number holds at every finite measurement
depth. We prove it by constructing a causal hidden-state model near
separable states generated by polynomial families of product vectors.
\end{abstract}
\maketitle

\section{Introduction}

Suppose every nonzero vector in the support of a bipartite state has
high Schmidt rank. How many copies might a Bell experiment need
before it can detect entanglement?

In local dimension five we give states for which the answer is finite
but arbitrarily large. On \(m\) copies the least Schmidt rank of a
nonzero vector in the support is \(3^m\). Yet every Bell experiment,
including one that detects entanglement, has the same statistics on a
suitable realization of Schmidt number at most \(2^m\). The two
realizations are related by partial transpose.

\subsection{Main result}
For a bipartite state \(Z\), let \(M(Z)\) be the least \(n\ge1\)
for which \(Z^{\otimes n}\) violates an ordinary Bell inequality.
Put \(M(Z)=\infty\) if no such \(n\) exists. In an ordinary test
each laboratory can measure all its registers jointly. Settings and
outcomes are finite, communication is forbidden and all trials count.
Write \(Z^\Gamma\) for transposition in the second laboratory. A state is
PPT if \(Z^\Gamma\) is positive semidefinite.

The Schmidt rank \(\SR(v)\) of a vector is the rank of its coefficient
matrix in product bases. The Schmidt number \(\SN(Z)\) is the least \(k\)
for which \(Z\) is a mixture of pure states of Schmidt rank at most \(k\)
\cite{TH}. Write \(\mathcal S_k=\{Z:\SN(Z)\le k\}\), so
\(\mathcal S_1=\Sep\) is the separable set. We measure distance to
sets in the Hilbert--Schmidt norm \(\|\cdot\|_F\).

\begin{theorem}\label{thm:main}
Fix \(D\ge4\) and put \(K=D+1-\lceil\sqrt{2D-1}\rceil\).
There is a family of PPT states \(Z_t\) on \(\C^D\otimes\C^D\) of rank
\(2D-1\) with the following properties for all sufficiently small
\(t>0\) outside a countable set.
\begin{enumerate}
\item For every positive integer \(m\), grouping the registers by laboratory,
\begin{equation}\label{eq:tworanks}
 \min_{0\ne v\in\ran Z_t^{\otimes m}}\SR(v) = K^m,
 \qquad \SN\big((Z_t^\Gamma)^{\otimes m}\big)\le 2^m .
\end{equation}
The state \(Z_t^\Gamma\) is positive definite and has Schmidt number two.
\item There are positive constants \(c,C\), independent of \(t\), such that
\begin{equation}\label{eq:distances}
 ct^2\le\dist(Z_t,\mathcal S_{K-1})\le\dist(Z_t,\Sep)\le Ct^2 .
\end{equation}
\item After adjusting \(c,C\), the first ordinary Bell violation satisfies
\begin{equation}\label{eq:timing}
 c t^{-2}\le M(Z_t)=M(Z_t^\Gamma)
       \le C t^{-2}\log(1/t).
\end{equation}
For \(nt^2\le c\), each state on \(n\) copies admits a causal hidden-state
model as in Section~\ref{sec:histories} for every finite sequence of
joint local measurements, separately for either trusted laboratory.
This remains true after conditioning on any positive-probability joint
success of local filters applied before the settings are chosen.
For some \(n\le Ct^{-2}\log(1/t)\), finite rank-one projective
measurements witness a violation on \(n\) copies.
\end{enumerate}
\end{theorem}

A pure state in any decomposition of a positive operator lies in its
range, since each summand vanishes on the kernel. Thus the first bound
in \eqref{eq:tworanks} also bounds the Schmidt number from below.
At \(D=5\) the two bases are already 3 and 2. They coincide at \(D=4\).
As \(D\) increases, \(K/D\) tends to one. The constants in
\eqref{eq:distances} and \eqref{eq:timing} may depend on \(D\)
and the fixed direction of perturbation.

Any positive admixture of white noise puts product vectors back into
the support. The one-copy Schmidt number bound survives noise on the
scale \(t^2\), by \eqref{eq:distances}. Corollary~\ref{cor:noise}
gives the Bell bounds under the same perturbations.

\subsection{Relation to earlier work}

Huber, Lami, Lancien and M\"uller-Hermes \cite{HLLM} constructed PPT
states with Schmidt number growing linearly in the local dimension.
Partial transpose can conceal a large Schmidt number from Bell
measurements. Hirsch and Huber \cite{HH} showed how this obstruction
persists under collective and sequential measurements. Park
\cite[Corollary 4.5]{Park} obtained a one-copy difference of \(D/2-2\)
in even dimension. Johnston and Lovitz \cite[Theorem 7]{JL} constructed
PPT states of almost maximal Schmidt number by adding a ray to a
low-rank separable reference with invertible partial transpose. Our
construction moves the support of such a reference without increasing
its dimension.

McBee \cite[Theorem 1]{McBee} obtained exact multiplicativity of the
Schmidt number against every bipartite partner. In his construction
with \(a=2\) and \(D=4s\), \(s\ge2\) an integer, the state and its
partial transpose have Schmidt numbers \(s\) and 2. The support of
the state contains product vectors. Take off-diagonal basis kets in
both complementary factors of \cite[Eq.~(1)]{McBee}. Our estimate
applies to every nonzero vector in the support of a power. It gives
no multiplicativity assertion for arbitrary partners.

Palazuelos \cite{Palazuelos} showed that taking copies of a Bell
local state can produce a violation. V\'ertesi and Brunner
\cite{VB} exhibited a bipartite PPT state that already violates a
Bell inequality on one copy. Masanes \cite{Masanes} characterized
distillability by a many-copy CHSH violation with local preprocessing.
Every distillable state admits an ordinary many-copy violation
\cite{Barizien,Zhang}. Whether \(M(Z)<\infty\) for every entangled
state remains open. For PPT states, Kuprel
\cite[Theorems A and B]{Kuprel} proved activation from filtered
realignment and constructed states in dimensions \(4\) by \(3\)
with an arbitrarily long finite delay. Yu \cite[Sec.~1]{YuTiming}
gave two-qutrit examples and entire balls with delay of order inverse
distance to separability up to a logarithm, even allowing filtering in
the lower bound.

The two estimates in \cite[Eq.~(2)]{YuTiming}
and \cite[Theorem 1]{YuSequential} apply to the same Horodecki states
\(H_\varepsilon\) with parameter \(3+\varepsilon\)
\cite[Eqs.~(4)--(5)]{HHH}. They give locality at every finite depth
through \(\lfloor 7/(25\varepsilon)\rfloor\) copies and an ordinary
violation by \(O(\varepsilon^{-1}\log(1/\varepsilon))\) copies
as \(\varepsilon\downarrow0\). We give the substitution in
Appendix~\ref{app:activation}. The support of \(H_\varepsilon\)
contains \(|0,1\rangle\). The difficulty here is to obtain this delay
while excluding nonzero vectors of Schmidt rank below \(K^m\) at every power \(m\).

\begin{table}[ht]
\centering\small
\caption{Schmidt rank and Bell delay in PPT constructions.}
\label{tab:compare}
\begin{tabular}{@{}p{.255\linewidth}p{.685\linewidth}@{}}
\toprule
Construction & Bound for the stated family\\
\midrule
Johnston--Lovitz \cite{JL} & One-copy Schmidt number at least \(\lceil D-\sqrt{2D-1}\rceil\).\\[3pt]
McBee \cite{McBee} & Exact Schmidt-number multiplication, including other partners.\\[3pt]
Yu \cite{YuTiming,YuSequential} & Two qutrits, delay at arbitrary finite depth and a quantitative ordinary violation.\\[3pt]
Theorem~\ref{thm:main} & Minimum support rank \(K^m\) at every power \(m\), a one-copy margin from \(\mathcal S_{K-1}\), and delayed violation in the same family.\\
\bottomrule
\end{tabular}
\end{table}

\subsection{How the two estimates meet}
The first ingredient is a tensor-power version of the antidiagonal
construction of Cubitt, Montanaro and Winter \cite{CMW}. A single
perturbation avoids all low-rank vectors at all powers. A quantitative
one-copy form measures how quickly the perturbed support leaves the
low-rank variety.

The second ingredient is Theorem~\ref{thm:frame}. Start from a separable
state obtained by integrating a polynomial family of product vectors
and let \(P\) be its support projection. For every nearby state \(Z\),
write \(e=\tr((I-P)Z)\). Under the spanning and measure hypotheses of
that theorem, a separable state can follow the motion of \(Z\) to
within \(O(e)\). The moving reference retains enough product vectors
to construct a causal model whenever \(ne\le c\). Our tilt gives
\(e=O(t^2)\). An explicit two-dimensional rotation in the realignment
test gives a gain of the same order.

\section{Measurements and conventions}\label{sec:models}

All spaces are finite-dimensional and complex. We write \(p_v=vv^*\)
without normalizing \(v\). A density matrix is positive semidefinite
with trace one. The trace norm is \(\|\cdot\|_1\), the operator norm
is \(\|\cdot\|_{\rm op}\), and \(I\) denotes the identity on the
indicated space.

A positive operator-valued measure (POVM) is a finite family of positive
operators summing to \(I\). For settings \(x,y\) and respective POVMs
\((A_{a|x})_a,(B_{b|y})_b\), the probabilities are
\[
 p(a,b|x,y)=\tr\big((A_{a|x}\otimes B_{b|y})Z\big).
\]
They are Bell local if they are averages of
\(p_A(a|x,\lambda)p_B(b|y,\lambda)\) under a probability law on
\(\lambda\) independent of \(x,y\), where \(p_A,p_B\) are conditional
probability distributions. A linear inequality valid for all such
tables is a Bell inequality. The transpose identity
\[
 \tr((A\otimes B)Z)=\tr((A\otimes B^{\mathsf T})Z^\Gamma)
\]
holds on whole laboratories at every power. Transposing the entire
second POVM is a bijection. Thus \(Z\) and \(Z^\Gamma\), when both are
states, give the same sets of ordinary Bell tables.

Sequential tests and filtering can reveal nonlocality missed by a single
measurement \cite{Gallego,Hirsch}. We describe the stronger model used
for the lower bound.

\subsection{A model that can answer the next measurement}\label{sec:histories}
All instruments have finitely many outcomes.
For a Hermitian operator \(X\) on \(A\otimes B\), put
\(\mathcal B_X(E)=\tr_A((E\otimes I)X)\). A measurement history on
Alice's side pulls back to an effect \(E\) on the original input.
At the root \(E=I\). Each choice of the next instrument gives a
refinement \(E=\sum_j E_j\) with \(E_j\ge0\). Indeed the adjoint of
the map for the history takes the next effects to these \(E_j\).
This description allows a quantum memory and joint operations across
all of Alice's copies.

\pagebreak[3]
\begin{definition}
A \emph{causal hidden-state representation} with Bob trusted consists of
density matrices \(\rho_\lambda\) on Bob's system and nonnegative
weights for every history \(h\), with effect \(E_h\), such that
\[
 \mathcal B_X(E_h)=\int w_h(\lambda)\rho_\lambda\,d\mu(\lambda),
 \qquad \sum_j w_{hj}(\lambda)=w_h(\lambda).
\]
One fixes the root law before the settings and the child weights when
the refinement is given, without knowing any later choices. The
weights may depend on the whole past, even when two histories have
the same effect. For a fixed number of copies one rule must work
for every finite refinement tree, irrespective of depth.
\end{definition}

For a state \(X\), sample \(\lambda\) from the root
probability law \(w_{\varnothing}(\lambda)\,d\mu(\lambda)\).
Alice answers with probabilities \(w_{hj}/w_h\) wherever \(w_h>0\).
Bob runs his instruments on \(\rho_\lambda\). For every Bob history
with effect \(F\),
\[
 \tr((E_h\otimes F)X)=\tr(F\mathcal B_X(E_h)).
\]
Thus the model gives the joint probabilities even on arbitrarily
rare branches. Zero-weight histories may be answered arbitrarily. Interchanging the two
laboratories gives the other direction of trust, possibly with a
different ensemble.

For a PPT state the model transfers to the partial transpose.
If the transposed laboratory is trusted, transpose its hidden density
matrices. If it is untrusted, transpose its effect tree, which preserves
refinements. Equivalently, conjugate the Kraus operators of each
instrument in fixed bases. The quantifier over all finite depths always
concerns a fixed number of copies.

\section{High minimum rank in all tensor powers}\label{sec:rank}

Identify \(\C^D\otimes\C^D\) with \(M_D(\C)\) by
\(|i,j\rangle\leftrightarrow E_{ij}\). We use the Hilbert--Schmidt
inner product. For a nonzero subspace \(L\), let
\(\sminr(L)=\min\{\operatorname{rank}X:0\ne X\in L\}\).
The tensor product of matrix spaces uses Kronecker products, precisely
the convention that groups registers by laboratory.

The largest dimension of \(L\) with \(\sminr(L)\ge K\) is
\((D-K+1)^2\) \cite[Theorem 11]{CMW}. Passing to tensor powers
requires control of arbitrary sums of simple tensors. Indeed,
two complex matrix spaces can each have minimum rank three while
their tensor product has minimum rank at most eight. Take the images
of the two Stinespring isometries in \cite[Theorem 1]{CHLMW} with
input dimension four and output dimension three. The Schmidt rank
of each image vector is the rank of the corresponding pure-input
output. Pure inputs suffice to minimize output rank, since the range
of a positive sum contains the range of each summand.

\begin{theorem}\label{thm:generic}
Let \(2\le K\le D\) and \(1\le r\le(D-K+1)^2\). For each \(m\ge1\)
the \(r\)-planes \(L\subset M_D(\C)\) satisfying
\(\sminr(L^{\otimes m})\ge K^m\) contain a nonempty Zariski open set.
The planes satisfying all these inequalities simultaneously are dense
and of full measure in every coordinate chart of the Grassmannian.
\end{theorem}

\begin{proof}
We first exhibit a single plane that works for all \(m\).
Index rows and columns from 0 to \(D-1\). On each antidiagonal \(i+j=s\)
of length \(l\ge K\), take the vectors obtained by evaluating a polynomial
of degree at most \(l-K\) at \(l\) distinct points. A nonzero vector has
at least \(K\) nonzero entries. The sum of the available dimensions is
\[
 (D-K+1)+2\sum_{j=1}^{D-K}j=(D-K+1)^2.
\]
On shorter antidiagonals use zero. Choose subspaces of these evaluation
spaces whose dimensions sum to \(r\), and let \(L_*\) be their direct
sum in the matrix space. This is the one-copy construction of
\cite{CMW}.

To see what happens under tensor powers, give a row tuple
\(i=(i_1,\dots,i_m)\) the weight
\(w(i)=\sum_{\nu=1}^m i_\nu(2D)^{\nu-1}\), and use the same weights for
columns. The level of an entry \((i,j)\) is \(w(i)+w(j)\).
No addition of digits produces a carry. Thus fixing a level fixes one
antidiagonal in each factor. The entries on this level form a vector
in the tensor product of the corresponding evaluation subspaces.

Every nonzero such vector has at least \(K^m\) nonzero coordinates.
Indeed, reshape a vector in \(U\otimes V\) into an array. Each row is
in \(V\) and each column in \(U\). A nonzero row therefore meets at
least the minimum support size of \(V\) many nonzero columns, each with
at least the minimum support size of \(U\) many entries. Induction gives
the claim. This is the support argument behind the diagonal case of
\cite[Lemma 3.13]{BCLSZ}.

In a nonzero \(X\in L_*^{\otimes m}\), take \(K^m\) nonzero entries
on the lowest occupied level. They have distinct rows and distinct
columns. Order them by increasing row weight, so that the associated
column weights decrease. In the square submatrix with these rows and
the columns in that order, every entry above the diagonal has smaller
level. These entries vanish, and the diagonal entries are nonzero.
This proves the rank bound.

We now show that for fixed \(m\) the planes failing the bound are
cut out by polynomial equations in each chart. Consider the pairs
\[
 (L,[X]),\qquad [X]\in\mathbb P(L^{\otimes m}),\qquad
                   \operatorname{rank}X<K^m .
\]
This incidence is closed in the product of the Grassmannian and
\(\mathbb P(M_{D^m}(\C))\). In a basis chart the first condition is
membership in the span of the \(r^m\) tensor basis vectors, expressed
by minors of the augmented list. The second condition is also given
by minors. Projection along a projective space is closed
\cite[Lemma 29.44.5]{Stacks}. The projected set omits \(L_*\), hence
is a proper algebraic subset. The Grassmannian is irreducible, as is
also seen from the surjection onto it from full-rank basis lists.
Each bad set therefore has Lebesgue measure zero in every chart.
A countable union still has measure zero.
\end{proof}

\subsection{How fast does a moving plane leave the low-rank locus?}
We need more than the existence of a nearby plane. In the construction
below the starting plane \(U\) contains product vectors, so the distance
from its perturbation to low-rank unit vectors goes to zero. The next
lemma gives the rate.

\begin{lemma}\label{lem:graph}
Let \(D,K,r\) satisfy the numerical hypotheses of
Theorem~\ref{thm:generic}. Fix any \(r\)-plane \(U\subset M_D(\C)\),
let \(P\) be its orthogonal projection and set \(Q=I-P\).
For almost every linear map
\(B:U\to U^\perp\), the graph \(U_t=(I+tB)U\) satisfies
\begin{equation}\label{eq:angle}
 \inf_{\|v\|=1,\ \SR(v)<K}\dist(v,U_t)\ \ge a_B |t|
\end{equation}
for some \(a_B>0\) and all sufficiently small real \(t\).
For the same \(B\), outside a countable set of real \(t\),
\(\sminr(U_t^{\otimes m})\ge K^m\) for every \(m\ge1\).
\end{lemma}

\begin{proof}
In the graph chart \(C\mapsto(I+C)U\), choose for each \(m\) a
nonzero polynomial \(F_m(C)\) vanishing on the bad locus in the proof
of Theorem~\ref{thm:generic}. If that locus is empty take \(F_m=1\).
Write \(f_m\) for the lowest nonzero homogeneous part of \(F_m\).
Choose \(B\) with \(f_m(B)\ne0\) for all \(m\), a full-measure condition.
Each \(F_m(tB)\) has only finitely many zeros. This proves the
simultaneous rank assertion.

If \eqref{eq:angle} failed, along a sequence \(t\to0\), \(t\ne0\),
there would be unit vectors \(v=v_t\) of rank below \(K\) with
\(\|Qv-tBPv\|=o(|t|)\). Indeed \(Q-tBP\) vanishes on the graph
and its norm stays bounded. Then \(\|Pv\|\to1\). Correct the slope by
a rank-one map,
\[
 B_t=B+\frac{(Qv/t-BPv)(Pv)^*}{\|Pv\|^2}.
\]
Now \(B_t\to B\) and \(v\) lies exactly on the graph of \(tB_t\).
Consequently \(F_1(tB_t)=0\). Dividing by \(t^{\deg f_1}\) and
passing to the limit gives \(f_1(B)=0\), a contradiction.
\end{proof}

Let \(P_t\) be the projection onto \(U_t\). Squaring
\eqref{eq:angle} and averaging over any decomposition into vectors of
rank below \(K\) gives
\(\tr((I-P_t)\rho)\ge a_B^2t^2\) for \(\rho\in\mathcal S_{K-1}\).
For a state \(Z\) supported on \(U_t\) the same trace vanishes. Hence
\begin{equation}\label{eq:witness}
 \dist(Z,\mathcal S_{K-1})\ge a_B^2 t^2/\sqrt{D^2-r}.
\end{equation}
This argument uses the angle estimate only at one copy. The exceptional
sets for tensor powers provide no uniform lower bound on angles.

\section{A tilt detected by realignment}\label{sec:disk}

A generic support gives the rank estimate. To ensure an eventual Bell
violation we shall choose the direction of motion in a particular open
set. We first find one direction with a strictly positive quadratic
gain in the realignment test.

\subsection{A separable state on a disk}
Write \(e_0,\ldots,e_{D-1}\) for the standard basis of \(\C^D\).
Let \(\nu\) be normalized area measure on \(|z|\le1/4\), and set
\[
 v(z)=\sum_{i=0}^{D-1}z^i e_i,\qquad X_z=p_{v(z)}/\|v(z)\|^2,\qquad
 Z_0=\int X_z\otimes X_z\,d\nu(z).
\]
The coefficient of \(z^j\) in \(v(z)\otimes v(z)\) is the sum of all
basis vectors with index sum \(j\). These \(2D-1\) vectors span the
support \(U\) of \(Z_0\) and are orthogonal. Johnston and Lovitz
\cite[Lemma 4]{JL} use a reference of the same rank obtained from
the projection onto a symmetric tensor power. Here the disk average
lets us control the coefficients in the realignment test.
The spanning vectors are symmetric under the swap \(F\) of the two
factors. On the other hand \(Z_0^\Gamma\)
is positive definite. A vector orthogonal to all
\(v(z)\otimes\overline{v(z)}\) gives a linear relation among
the monomials \(z^i\bar z^j\) on the disk. There is no such nonzero
relation, since \(z,\bar z\) are an invertible complex linear change
of the two real coordinates.

\begin{lemma}\label{lem:two}
Every positive definite separable state is interior to the cone of
positive operators of Schmidt number at most two.
\end{lemma}
\begin{proof}
The cone is closed by compactness of the normalized generators.
Suppose a Hermitian \(H\), nonnegative on vectors of Schmidt rank at
most two, pairs to zero with the given state. In a finite separable
decomposition each product vector \(u\) with positive weight has
\(u^*Hu=0\). For any two such vectors \(u,v\), the form is nonnegative
on \(u+zv\) for every complex \(z\), hence \(u^*Hv=0\). The vectors
span the full space by positive definiteness. Thus \(H=0\), proving
interiority by separation.
\end{proof}

For \(B:U\to U^\perp\) let
\[
 V_t=(I+tB)(I_U+t^2B^*B)^{-1/2},\qquad
 Z_t=V_t Z_0 V_t^* ,
\]
where \(I\) in the first factor denotes the inclusion of \(U\).
The map \(V_t\) is an isometry onto \(U_t\). In particular
\(\operatorname{rank} Z_t=2D-1\). By continuity and
Lemma~\ref{lem:two}, \(Z_t^\Gamma\) is positive definite of Schmidt
number at most two for small \(t\). The mass outside \(U\) is
\begin{equation}\label{eq:tiltleak}
 e_t=\tr((I-P)Z_t)=\|(I-P)V_t Z_0^{1/2}\|_F^2=O(t^2).
\end{equation}

\subsection{The test}\label{sec:test}
In a common orthonormal basis \((H_i)\) of the real Hilbert space
of Hermitian matrices define
\[
 R(Z)_{ij}=\tr((H_i\otimes H_j)Z),\qquad \gamma(Z)=\|R(Z)\|_1.
\]
Complexifying and changing to matrix units gives the usual realignment
norm, since both basis changes act by unitaries. The computable cross norm or
realignment criterion \cite{RudolphCross,CW,Rudolph} follows here from
\(\gamma(A\otimes B)=\|A\|_F\|B\|_F\le1\) for states \(A,B\) and
convexity. In particular a separable state cannot have \(\gamma>1\).
Orthonormality also gives
\[
 \tr R(Z)=\tr(FZ),\qquad
 |\gamma(Z)-\gamma(W)|\le D\|Z-W\|_F ,
\]
using \(F=\sum_i H_i\otimes H_i\) and the trace norm bound in
dimension \(D^2\).

\begin{lemma}\label{lem:gain}
There is a nonempty open set of \(B:U\to U^\perp\) such that
\(\gamma(Z_t)\ge1+c_Bt^2\) for some \(c_B>0\) and all sufficiently
small \(t\).
\end{lemma}
\begin{proof}
Radial symmetry makes \(u=|0,0\rangle\) an eigenvector of \(Z_0\),
of eigenvalue \(a=\int\|v(z)\|^{-4}\,d\nu(z)\ge(15/16)^2\).
Take \(\phi=(|1,2\rangle-|2,1\rangle)/\sqrt2\), and first use
the slope \(B_*=\phi u^*\). It moves just one eigenvector. With
\(\epsilon=t/\sqrt{1+t^2}\),
\[
 Z_t=Z_0+a(p_{\sqrt{1-\epsilon^2}u+\epsilon\phi}-p_u).
\]
The swap expectation loses
\(2a\epsilon^2\). We recover more than
this loss by rotating two coordinates in the dual test for the
trace norm.

Choose \(H_i=(E_{0i}+E_{i0})/\sqrt2\) for \(i=1,2\), and abbreviate
\(R=R(Z_t)\). Neither of the two diagonal entries changes under the tilt.
Integration over the argument of \(z\) gives
\[
 b=R_{11}+R_{22}=\int\frac{|z|^2+|z|^4}{\|v(z)\|^4}\,d\nu(z),
 \qquad 0<b\le17/256 .
\]
The matrix elements of \(H_1\otimes H_2\) and \(H_2\otimes H_1\)
between \(u\) and \(\phi\) are \(1/(2\sqrt2)\) and
\(-1/(2\sqrt2)\). Thus \(s=R_{12}-R_{21}=\sqrt2\,a\epsilon
\sqrt{1-\epsilon^2}\). Pairing \(R\) with a rotation on this plane
and the identity on the remaining coordinates gives, after maximizing
\(b\cos\theta+s\sin\theta\),
\begin{equation}\label{eq:rotation}
 \gamma(Z_t)\ge\tr R-b+\sqrt{b^2+s^2}
 =1+\left(\frac{a^2}{b}-2a\right)t^2+O(t^4).
\end{equation}
The displayed coefficient is positive by the bounds on \(a,b\).

For a general slope the swap expectation is
\(1-2\tr(P_-Z_t)\), where \(P_-=(I-F)/2\). Since \(P_-U=0\),
the loss starts at order \(t^2\). The diagonal sum is \(b+O(t)\)
and the skew difference vanishes at zero. Rationalizing the gain
\(\sqrt{b(t)^2+s(t)^2}-b(t)\) shows that its quadratic coefficient
is \(s'(0)^2/(2b)\). Both quadratic coefficients vary continuously
with \(B\), by the formula for \(V_t\). Their strict difference at
\(B_*\) persists on an open neighborhood.
\end{proof}

Take \(K\) as in Theorem~\ref{thm:main}. Since
\(2D-1\le(D-K+1)^2\), the open set in Lemma~\ref{lem:gain} meets
the full-measure set in Lemma~\ref{lem:graph}. Fix one such slope
for the rest of the proof. This order of choice is important. The
specific slope \(B_*\) leaves \(|D-1,D-1\rangle\) in the support.

The largest angle between \(U\) and \(U_t\) is
\(\arctan(t\|B\|_{\rm op})\) for \(t>0\), by maximizing
\(t\|Bu\|/\|u\|\) over nonzero \(u\in U\). In the decomposition
\(U\oplus U^\perp\), put \(A_t=(I_U+t^2 B^*B)^{-1/2}\) and
\(W_t=A_t Z_0 A_t=Z_0+O(t^2)\) on \(U\). Then
\[
 Z_t=\begin{pmatrix}
 W_t & tW_tB^*\\ tBW_t & t^2 BW_tB^*
 \end{pmatrix}.
\]
The off-diagonal blocks explain why approximating \(Z_t\) by \(Z_0\)
alone would give an error of order \(t\).

\newpage
\section{Bell delay near a holomorphic product frame}\label{sec:frame}

Let \(P\) project onto the support of a separable reference state \(Z_0\)
and put \(Q=I-P\). Moving the support through an angle of order \(t\)
can change the off-diagonal block \(QZP\) by order \(t\), even when only
order \(t^2\) of the mass of \(Z\) lies outside \(P\). For the references
considered here we can reproduce that off-diagonal block to first order
by moving just one factor in a product decomposition. This is why the
mass outside \(P\) controls the number of copies. Figure~\ref{fig:motion}
shows the estimates for the family in Section~\ref{sec:disk}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\definecolor{inkblue}{RGB}{18,68,108}
\definecolor{ochre}{RGB}{152,63,19}
\fill[inkblue!15] (0,1.2) rectangle (3.4,3.2);
\fill[inkblue!15] (0,0) rectangle (2.2,1.2);
\draw[thick] (0,0) rectangle (3.4,3.2);
\draw (2.2,0)--(2.2,3.2) (0,1.2)--(3.4,1.2);
\node at (1.1,2.2) {\(Z_0+O(t^2)\)};
\node at (2.8,2.2) {\(O(t)\)};
\node at (1.1,.6) {\(O(t)\)};
\node[ochre] at (2.8,.6) {\(O(t^2)\)};
\node[above] at (1.1,3.2) {\(U\)};
\node[above] at (2.8,3.2) {\(U^\perp\)};
\node[left] at (0,2.2) {\(U\)};
\node[left] at (0,.6) {\(U^\perp\)};
\node at (1.7,-.6) {(a) Blocks of \(Z_t\)};
\begin{scope}[shift={(4.75,1.5)}]
\draw[inkblue,line width=2.4pt] (0,0)--(3,0);
\draw[thick,densely dashed] (3,0)--(5.6,0);
\draw[ochre,line width=2.4pt] (5.6,0)--(8.2,0);
\draw[-{Stealth}] (8.2,0)--(8.7,0) node[right] {\(n\)};
\draw (0,.1)--(0,-.1) node[below] {\(1\)};
\draw (3,.1)--(3,-.1) node[below] {\(ct^{-2}\)};
\draw (5.6,.1)--(5.6,-.1) node[below] {\(Ct^{-2}\log(1/t)\)};
\node[inkblue,above,align=center] at (1.5,.15) {causal hidden-state\\models};
\node[above] at (4.3,.15) {\(M(Z_t)\)};
\node[ochre,above] at (7.1,.15) {Bell violation};
\node at (4.35,-2.1) {(b) Number of copies};
\end{scope}
\end{tikzpicture}
\caption{The largest angle between the supports is of order \(t\).
In (a), \(U=\ran Z_0\). Adding a positive operator of trace
\(O(t^2)\) to the sum of the three shaded blocks gives the separable
operator \(T\) of Lemma~\ref{lem:moving-frame}.
The unshaded block also has trace \(O(t^2)\). In (b), the dashed
interval brackets the first Bell violation. Extra copies can be
ignored. The horizontal scale is schematic.}
\label{fig:motion}
\end{figure}

\begin{theorem}[Delay in terms of mass outside the support]\label{thm:frame}
Let \(A,B\) be finite-dimensional complex Hilbert spaces. Let \(x(z)\in A\)
and \(y(z)\in B\) have holomorphic polynomial coordinates in
\(z\in\C^s\), with values spanning \(A\) and \(B\), respectively.
Suppose a positive Borel measure \(\nu\) dominates a positive multiple
of Lebesgue measure on some open ball and
\[
 w(z)=x(z)\otimes y(z),\qquad
 Z_0=\int w(z)w(z)^*\,d\nu(z),\qquad \tr Z_0=1 .
\]
Let \(P\) be the support projection of \(Z_0\).
There are a neighborhood of \(Z_0\) and constants \(C,c>0\) such that
every state \(Z\) in this neighborhood, with
\(e=\tr((I-P)Z)\), has the following properties.
\begin{enumerate}
\item \(Z^\Gamma\) is positive definite, and some separable state
\(\tau\) satisfies \(\|Z-\tau\|_1\le Ce\), where \(\|\cdot\|_1\)
is the trace norm.
\item For every positive integer \(n\) with \(ne\le c\), both
\(Z^{\otimes n}\) and \((Z^\Gamma)^{\otimes n}\) admit causal
hidden-state models for arbitrary joint local instruments of every
finite depth. Either laboratory may be trusted, with separate models.
The same conclusions about the models hold after local filters performed
before the settings are chosen, conditional on any fixed joint success
of positive probability.
\end{enumerate}
The constants depend only on the reference frame and measure.
\end{theorem}

For the disk of Section~\ref{sec:disk} we use \(x=y=v\), absorbing
the factor \(\|v(z)\|^{-4}\) into the measure.

The proof has two parts. First we choose \(\tau\) so that its product
decomposition retains a uniformly weighted family of rays over a box.
Then we use those rays to construct a model for small perturbations of
\(\tau^{\otimes k}\). The radius of this second construction decreases
exponentially in \(k\). Expanding \(Z^{\otimes n}\) in powers of
\(Z-\tau\) will let us use the radius for \(k\) copies only on terms
of degree \(k\).

\subsection{Moving the separable reference}

Write \(U=\ran P\). Choose a closed box \(J\) of positive volume in
the real coordinates of the ball in Theorem~\ref{thm:frame}, small
enough that \(\|x\|\) and \(\|y\|\) are bounded away from zero on \(J\).
Such a box exists since a nonzero polynomial cannot vanish on an open
set. In particular \(\nu(J)<\infty\) by the trace assumption. The span
of the vectors \(w(z)\) on \(J\) is \(U\). Indeed, a linear functional
vanishing on these vectors vanishes identically on \(w\) by polynomial
continuation. Conversely, \(v\in\ker Z_0\) implies
\(\int |v^*w|^2\,d\nu=0\), hence \(v^*w=0\) on \(J\).

We use the following consequence of holomorphy. If \((a_i)\) and
\((b_j)\) are two linearly independent lists of holomorphic polynomials,
the mixed products \(a_i\overline{b_j}\) are linearly independent on \(J\).
In a polynomial identity on \(J\), changing from real coordinates
to \(z,\bar z\) is an invertible complex linear substitution.
The two lists then involve disjoint sets of formal variables,
so their products are independent by the tensor product basis rule.
Applied to the coordinates of \(x\) and \(y\), this shows that
\(x(z)\otimes\overline{y(z)}\) spans \(A\otimes B\) on \(J\).
Consequently \(Z_0^\Gamma\) is positive definite, as is \(Z^\Gamma\)
for \(Z\) sufficiently close to \(Z_0\).

\begin{lemma}\label{lem:moving-frame}
For \(Z\) as in Theorem~\ref{thm:frame} sufficiently near \(Z_0\),
one can choose \(\tau\) in the first conclusion so that
\begin{equation}\label{eq:frame-mixture}
 \tau=\omega\sigma+(1-\omega)\sigma',\qquad
 \sigma=\int_J X(z)\otimes Y(z)\,d\mu(z).
\end{equation}
Here \(0<\omega<1\) is independent of \(Z\), \(\sigma'\) is separable,
and \(\mu\) is uniform probability measure on \(J\).
The rank-one projectors \(X,Y\) are obtained by normalizing polynomial
vectors in the real coordinates of \(z\). These vectors have bounded
degrees, with coefficients converging to those of \(x,y\) as \(Z\to Z_0\).
\end{lemma}

\begin{proof}
Choose a real polynomial \(h\) and an \(A\)-valued polynomial
\(g\), both in real coordinates, satisfying
\begin{align}
 \int_J hww^*\,d\nu &= P(Z-Z_0)P, \label{eq:frame-h}\\
 \int_J (g\otimes y)w^*\,d\nu &= QZP. \label{eq:frame-g}
\end{align}
To see that \eqref{eq:frame-h} is solvable, take a real basis \(H_i\)
of the Hermitian operators on \(U\). The real polynomials \(w^*H_iw\)
are linearly independent by the mixed product observation applied
to the coordinates of \(w\) in a basis of \(U\). Their Gram matrix in
\(L^2(J,\nu)\) is invertible. Taking \(h\) in their real span therefore
matches every pairing of \eqref{eq:frame-h} with the \(H_i\).

For \eqref{eq:frame-g}, the mixed products \(y_i\overline{w_j}\)
in bases of \(B\) and \(U\) are also independent. Taking each
coordinate of \(g\) in the complex span of their conjugates lets us match
an arbitrary map \(U\to A\otimes B\) by the same Gram matrix argument.
Both solutions depend linearly on the prescribed matrices over the
respective scalar fields. In particular, for a fixed constant \(C_1\),
\[
 \|h\|_{\infty,J}\le C_1\|Z-Z_0\|_F,\qquad
 \|g\|_{\infty,J}\le C_1\|QZP\|_F .
\]

Extend \(h,g\) by zero off \(J\) and put \(u=1+h\).
Shrinking the neighborhood ensures \(1/2\le u\le 3/2\).
We change the weight of \(w\) by \(u\) and replace \(x\) by \(x+g/u\).
By \eqref{eq:frame-h} and \eqref{eq:frame-g} the resulting separable
operator is
\begin{align*}
 T&=\int u\bigl(w+(g\otimes y)/u\bigr)
                \bigl(w+(g\otimes y)/u\bigr)^*\,d\nu\\
  &=PZP+QZP+PZQ+R,\qquad
 R=\int_J \frac{(g\otimes y)(g\otimes y)^*}{u}\,d\nu .
\end{align*}
The error \(R\) is positive and has trace at most
\(C_2\|QZP\|_F^2\). Positivity of \(Z\) gives
\[
 \|QZP\|_F^2
 \le \|QZ^{1/2}\|_F^2\,\|Z^{1/2}P\|_F^2
 = e(1-e).
\]
Since \(Z-T=QZQ-R\), it follows that
\(\|Z-T\|_1\le(1+C_2)e\). Normalizing \(T\) to trace one costs
\(|\tr T-1|\le\|Z-T\|_1\) in trace norm. This gives the required \(\tau\).

On \(J\) take \(X,Y\) to be the projectors onto \(ux+g,y\).
The density multiplying \(X\otimes Y\) relative to \(\nu\) is
\[
 \frac{\|ux+g\|^2\,\|y\|^2}{u\,\tr T}.
\]
It has a uniform positive lower bound on \(J\), since the coefficients
of \(h,g\) tend to zero. The measure assumption gives
\eqref{eq:frame-mixture} upon subtracting a fixed multiple of \(\mu\)
from the resulting probability measure on product states.
\end{proof}

\subsection{Uniform estimates for collective effects}

The ensemble in \eqref{eq:frame-mixture} has two useful features.
A positive test on one side rarely has very small overlap with its
random ray. Even after weighting by the square of this overlap, the
other ray still has a positive definite average. We need estimates on
both quantities for entangled tests across arbitrarily many copies.

For a density matrix \(H\) on \(A\) put \(q_H(z)=\tr(HX(z))\).
For independent samples \(z_1,\ldots,z_k\) from \(\mu\) write
\(X_{[k]}=\bigotimes_{i=1}^k X(z_i)\), and define \(Y_{[k]}\)
in the same way. We use \(q_H=\tr(HX_{[k]})\) when \(H\) acts on
\(A^{\otimes k}\).

\begin{lemma}\label{lem:frame-estimates}
There are constants \(\eta>0\), \(L<\infty\) and \(0<\lambda\le 1\)
such that for every \(k\ge 1\) and every density matrix \(H\) on
\(A^{\otimes k}\),
\begin{equation}\label{eq:frame-estimates}
 \E q_H^{-\eta}\le L^k,\qquad
 \E\bigl[q_H^2 Y_{[k]}\bigr]\succeq\lambda^k I_{B^{\otimes k}}.
\end{equation}
The constants work uniformly for the frames of
Lemma~\ref{lem:moving-frame} near \(Z_0\), also with either factor
conjugated or the two factors exchanged.
\end{lemma}

\begin{proof}
We first recall an elementary polynomial estimate. On the fixed box \(J\),
polynomials \(f\) of bounded coordinate degrees and coefficient norm at
least one satisfy
\begin{equation}\label{eq:frame-sublevel}
 \mu\{|f|<s\}\le C_3 s^\alpha \qquad (0<s<1)
\end{equation}
for some \(C_3,\alpha>0\) depending only on the box and degree bounds.
Use the maximum absolute coefficient as the norm. We may rescale the box
to a unit cube since the change of coefficients is invertible and
changes the lower bound by at most a fixed factor. In one
variable of degree at most \(N\ge1\), a sublevel set of measure \(v>0\)
contains \(N+1\) points separated by \(v/(3(N+1))\). Indeed, deleting
an interval of this radius on either side of each chosen point leaves
positive measure after \(N\) choices. Lagrange interpolation at these
points bounds every coefficient by \(C_N s v^{-N}\). In several variables,
view \(f\) as a polynomial in the first variable. Some coefficient, a
polynomial in the remaining variables, has coefficient norm at least one.
The set where its modulus is below \(\sqrt{s}\) has measure at most
\(C'\,s^{\alpha'/2}\) by induction. On the other slices the one-variable
argument gives a bound \(C_N s^{1/(2N)}\). This proves
\eqref{eq:frame-sublevel}, including for complex coefficients.

Write \(X=p_a/\|a\|^2\), where \(a=ux+g\) on \(J\). At the original
frame every polynomial \(v^*x\) with \(\|v\|=1\) has nonzero coefficient
norm by spanning. Compactness of the unit sphere and continuity in the
coefficients give a uniform positive lower bound on the coefficient
norm of \(v^*a\) in the
whole neighborhood. Also \(\|a\|\) is uniformly bounded above.
For \(H=p_v\), \eqref{eq:frame-sublevel} thus gives
\(\mu\{q_H<s\}\le C_4 s^{\alpha/2}\). Summing on dyadic intervals
gives \(\E q_H^{-\eta}\le L\) for \(0<\eta<\alpha/2\). Convexity of
\(s\mapsto s^{-\eta}\) extends this to arbitrary density matrices by
spectral decomposition.

For a unit vector \(v\in B\),
\(\E[q_H^2 v^*Yv]>0\) at the original frame. Indeed \(q_H\) and
\(v^*Yv\) are positive almost everywhere by the same polynomial argument.
Taking the minimum over \(H,v\) and using continuity in the frame
gives the second inequality of \eqref{eq:frame-estimates} for \(k=1\),
with a uniform \(\lambda>0\).

For \(k\) sites we use the compression argument of
\cite[Sec.~3]{YuTiming}. Fix \(z_2,\ldots,z_k\). Compress \(H\)
against the corresponding tensor of unit rays on these sites to obtain
a positive one-site matrix \(H_1\). Its trace is
\[
 r=\tr\bigl[(\tr_1 H)(X(z_2)\otimes\cdots\otimes X(z_k))\bigr].
\]
In particular \(r>0\) almost everywhere by the negative moment bound
at \(k-1\). Applying the one-site bounds to \(H_1/r\) yields
\[
 \E_{z_1} q_H^{-\eta}\le Lr^{-\eta},\qquad
 \E_{z_1}\bigl[q_H^2Y(z_1)\bigr]\succeq\lambda r^2 I_B .
\]
Tensor the latter inequality with the remaining \(Y\)'s and integrate.
Both estimates now follow by induction applied to \(\tr_1 H\).
Conjugation and exchange preserve the spanning and degree hypotheses,
so we may take common constants over the finitely many choices.
\end{proof}

\subsection{A causal model on an exponentially small neighborhood}

At each node of a sequence of measurements a model must split the
probability of the current history before it knows
how any child will be refined. Lemma~\ref{lem:causal} in
Appendix~\ref{app:causal} gives such a model for perturbations of a finite
ensemble under two bounds on its overlaps. The key is to allow a set
of representations at each node and to show that every member of the
set splits into allowed representations at the children. Only the
conditional operators must be positive. The perturbed operator itself
may be indefinite.

\begin{lemma}\label{lem:frame-ball}
For \(\tau\) as in Lemma~\ref{lem:moving-frame} there is \(\rho>0\),
uniform in \(Z\) near \(Z_0\), such that for
every \(k\ge1\) and every traceless Hermitian \(H\) with
\(\|H\|_F\le\rho^k\), the conditional operators of
\(\tau^{\otimes k}+H\) admit a causal hidden-state representation
for every finite depth. This holds in either direction and with
\(\tau^\Gamma\) in place of \(\tau\).
\end{lemma}

\begin{proof}
Consider first \(\sigma\) in \eqref{eq:frame-mixture}, with \(B\)
trusted. Take \(0<\gamma\le 1\) small enough that
\(2^\eta L\gamma^\eta\le\lambda^2/16\). By
Lemma~\ref{lem:frame-estimates}, for every density matrix \(F\)
on \(A^{\otimes k}\),
\[
 \Pr\{q_F<2\gamma^k\}
 \le 2^\eta L^k\gamma^{k\eta}
 \le (\lambda^2/16)^k .
\]
To obtain a finite ensemble fix \(k\) and partition \(J\) into boxes
on whose closures \(X\) oscillates by at most \(\gamma^k/k\)
in operator norm. On each box replace the uniform distribution by a
finite probability measure on its closure preserving the averages of
\[
 X\otimes Y,\qquad X\otimes X\otimes Y .
\]
Such a measure exists because the joint range of the two continuous
fields on the closed box is compact and its convex hull is compact in
finite dimensions. Mix the measures with weights equal to the relative
volumes of their boxes.

Taking \(k\) independent draws now gives a finite decomposition of
\(\sigma^{\otimes k}\). The second preserved average ensures that
\(\E[q_F^2Y_{[k]}]\) is unchanged for every \(F\). Indeed this matrix
is the contraction of the \(k\)-fold tensor power of that average
against \(F\otimes F\) after regrouping the factors.
Couple each continuous draw to a discrete draw in the same closed box.
Telescoping the difference of the two tensor products shows that
\(X_{[k]}\) changes by at most \(\gamma^k\) in operator norm.
Thus the discrete probability of \(q_F<\gamma^k\) is at most
\((\lambda^2/16)^k\). The same ensemble works for all tests \(F\)
at the chosen \(k\).

Apply Lemma~\ref{lem:causal} with \(b=\dim B\) and \(D_B=b^k\). The lemma gives radius \(c_0^k\),
where \(c_0=(\lambda^5\gamma/(2^{18}b))^2\).
In \(\tau^{\otimes k}\) the component \(\sigma^{\otimes k}\)
has weight \(\omega^k\) and all remaining components are separable.
Assigning \(H/\omega^k\) to this component gives the claim for
\(\rho=\omega c_0\). This use of the appendix requires its conclusion
for Hermitian perturbations, since the adjusted component may be
indefinite. The representation concerns its positive conditional
operators. The same construction with \(Y\) conjugated gives the
claim for \(\tau^\Gamma\). Exchange the two factors for the opposite
direction and take the smaller radius constant.
\end{proof}

\subsection{Allocating the perturbation among copies}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:frame}]
Write \(\Delta=Z-\tau\), \(a=\|\Delta\|_F\le Ce\), and suppose
\(a>0\), since otherwise the state is separable.
We use Yu's allocation over all subsets \cite[Sec.~4]{YuTiming}.
Compare the single exceptional site in \cite[Sec.~5]{YuSequential}. On
a subset of size \(k\) the perturbation has norm \(a^k\), precisely
the dependence on \(k\) needed in Lemma~\ref{lem:frame-ball}.

For each nonempty \(S\subseteq\{1,\ldots,n\}\) put
\(p_S=(a/\rho)^{|S|}\). For \(na\le \rho\log 2\) we have
\[
 \sum_{S\ne\varnothing}p_S=(1+a/\rho)^n-1\le 1.
\]
Writing tensor powers with site sets as superscripts and returning
each factor to its original position gives the identity
\begin{align*}
 Z^{\otimes n}
 &=\Bigl(1-\sum_{S\ne\varnothing}p_S\Bigr)\tau^{\otimes n}\\
 &\quad+\sum_{S\ne\varnothing}p_S
 \left(\tau^{\otimes S}+\frac{\Delta^{\otimes S}}{p_S}\right)
 \otimes\tau^{\otimes S^c}.
\end{align*}
In each parenthesis the perturbation is traceless and has
Hilbert--Schmidt norm \(\rho^{|S|}\). The lemma supplies its model.

It remains to check that the systems on \(S^c\) can accompany this
model even when a laboratory measures all \(n\) systems jointly.
Sample a pure product decomposition of the separable state on \(S^c\)
before the measurements begin. On the untrusted side compress every
history effect against the same sampled unit vector on \(S^c\).
Compression is positive, sends the root identity to the identity,
and preserves every sum of children equal to a parent. The model
on \(S\) can therefore respond to the compressed refinements in order.
The trusted laboratory adjoins its sampled state on \(S^c\) to its
hidden state. Averaging reproduces all the conditional operators of
the indicated tensor product. Finally sample the term in the displayed
expansion with its prescribed probability. This argument only tensors
a model with a separable state.

Partial transpose preserves the Hilbert--Schmidt norm and sends
\(\tau\) to a separable state. Repeating the expansion with
\(\tau^\Gamma,\Delta^\Gamma\) proves the same bound for \(Z^\Gamma\).
Taking \(c=\rho\log(2)/C\) works for both states and both directions.

For the filtering assertion, include the local filters as initial
instruments, as in the parent-effect constructions of
\cite[Secs.~3--4]{ZCfilter} and \cite[Secs.~3--4]{YuTiming}.
Let \(d\pi(\lambda)\) be the root law, \(p_s(\lambda)\) the
untrusted response probability for success and \(\Phi_s\) the trusted
success map. After joint success the law is proportional to
\[
 p_s(\lambda)\,\tr\Phi_s(\rho_\lambda)\,d\pi(\lambda).
\]
It is independent of the later settings. Discard zero-weight labels
and use \(\Phi_s(\rho_\lambda)/\tr\Phi_s(\rho_\lambda)\) at the others. The subsequent
refinements use the original causal responses. Mixtures of accepted
pre-setting product branches follow by conditioning on the branch
and mixing with the posterior weights. This conditioning uses only
events preceding the choice of settings.
\end{proof}

\begin{example}[A reference of codimension one]
Let \(d\ge2\) and let \(\psi=d^{-1/2}\sum_{i=1}^d|ii\rangle\).
The reference \(Z_0=(I-p_\psi)/(d^2-1)\) is the partial transpose
of the Werner state \((I-F/d)/(d^2-1)\) \cite{Werner}. For states
\(Z\) close to \(Z_0\), Theorem~\ref{thm:frame} gives the causal
models whenever \(n\langle\psi,Z\psi\rangle\le c\).

To see this, take a standard complex Gaussian vector \(y\) and
an independent skew-symmetric matrix \(S\) whose entries above the
diagonal are independent centered circular Gaussians of variance
\(1/d\). Both \(Sy\) and \(y\) span \(\C^d\) as the inputs vary.
Indeed \(Sy\) can realize each basis vector using a single pair of
indices. The covariance of \(Sy\) conditional on \(y\) is
\((\|y\|^2I-\bar y y^{\mathsf T})/d\). Thus
\[
 \E[p_{Sy}\otimes p_y]
 =\tfrac1d\big((d+1)I-(I+d p_\psi)\big)=I-p_\psi ,
\]
by the Gaussian fourth moment
\(\E[y_i\bar y_j y_k\bar y_l]=
\delta_{ij}\delta_{kl}+\delta_{il}\delta_{kj}\).
Dividing the Gaussian measure by \(d^2-1\) gives the required
polynomial representation.
\end{example}

\section{The first violation}\label{sec:proof-main}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix the slope chosen in Section~\ref{sec:disk}. By
Lemma~\ref{lem:graph}, outside the countable exceptional set the
minimum rank is at least \(K^m\). To see equality, observe that
\[
 (D-K)^2=(\lceil\sqrt{2D-1}\rceil-1)^2<2D-1=\dim U_t .
\]
The dimension bound of \cite[Theorem 11]{CMW} at \(K+1\) therefore
forces a nonzero vector in \(U_t\) of rank at most \(K\). Its
\(m\)-fold tensor power attains \(K^m\). This gives equality for
the minimum support rank, without determining the Schmidt number.
Tensoring one-copy decompositions gives the transpose bound.
Since \(K\ge2\), \(Z_t\) is entangled. So is \(Z_t^\Gamma\), since
partial transpose preserves separability in both directions. Its
Schmidt number is therefore exactly two.

Apply Theorem~\ref{thm:frame} to \(x(z)=y(z)=v(z)\) with the measure
\(\|v(z)\|^{-4}d\nu(z)\). The vectors span by polynomial independence
and the weight is bounded below on the disk. By \eqref{eq:tiltleak}
we have \(e_t=O(t^2)\). This gives the upper distance bound and the
causal models whenever \(nt^2\le c\). The opposite distance bound
is \eqref{eq:witness}.

By Proposition~\ref{prop:activation} and Lemma~\ref{lem:gain}, it
suffices for violation that \((1+c_Bt^2)^n>36n^2D\).
Take \(n=\lceil A t^{-2}\log(1/t)\rceil\) with \(Ac_B>4\).
After taking logarithms and dividing by \(\log(1/t)\), the two sides
tend to \(Ac_B\) and \(4\), respectively. The transpose identity
in Section~\ref{sec:models} completes the proof.
\end{proof}

\subsection{Two consequences}
For \(D=5\) the reference has rank \(9=(5-3+1)^2\), exactly the
largest dimension of a subspace with minimum rank three. Adding even
one more dimension to the support would preclude this minimum rank.
The isometry \(V_t\) moves the nine-plane. For the resulting
state, every decomposition at power \(m\) uses only vectors of rank
at least \(3^m\), although all its Bell correlations can be obtained
from a state of Schmidt number at most \(2^m\).

The two orders in Figure~\ref{fig:motion} also give a useful noise
scale. Write \(\mathcal D\) for the set of density matrices on the
fixed bipartite space.

\begin{corollary}\label{cor:noise}
For some \(\alpha>0\) and every sufficiently small \(t\) as in
Theorem~\ref{thm:main}, each \(W\in\mathcal D\) with
\(\|W-Z_t\|_F\le\alpha t^2\) is PPT, has \(\SN(W)\ge K\)
and \(\SN(W^\Gamma)=2\), and satisfies
\eqref{eq:distances} and \eqref{eq:timing} with \(W\) in place of
\(Z_t\), with constants uniform in \(W,t\). The lower interval still
allows the causal models in the theorem.
\end{corollary}
\begin{proof}
Distance to a fixed set is 1-Lipschitz. Choose \(\alpha\) below
half the lower constant in \eqref{eq:distances} and smaller than
\(c_B/(2D)\). Then \(\gamma(W)\ge1+c_Bt^2/2\), and
\(\tr((I-P)W)\le e_t+\|I-P\|_F\alpha t^2\). Theorem~\ref{thm:frame}
and Proposition~\ref{prop:activation} give the asserted time bounds.
As \(t\) tends to zero, \(W^\Gamma\) tends uniformly to the positive
definite state \(Z_0^\Gamma\), so \(W^\Gamma\) is positive definite
for small \(t\).
Lemma~\ref{lem:two} gives the upper bound two for its Schmidt number,
and entanglement gives equality.
\end{proof}

\begin{corollary}\label{cor:group}
Every integer \(r\ge2\) is the first ordinary violating power of
some PPT state.
\end{corollary}
\begin{proof}
Take \(M=M(Z_t)>(r-1)^2\) and set \(b=\lceil M/r\rceil\). Since
\(b\le(M+r-1)/r\), we have \((r-1)b<M\le rb\).
Use \(Z_t^{\otimes b}\) as the state. On \(r\) blocks the experiment
can ignore the unused copies on every trial.
\end{proof}

For \(r=1\) a PPT example is already given by \cite{VB}.
The regrouping argument applies equally to the delayed examples of
\cite{Kuprel,YuTiming}. It uses the actual first violation, whose
index our estimates need not determine. In particular it gives no
hidden-state guarantee up to the last local block and no assertion
that the first violating test is projective. The local dimension
after grouping is \(D^b\).

\section{Concluding remarks}

Even when a Bell experiment on \(Z_t^{\otimes m}\) detects
entanglement, its statistics admit a realization of Schmidt number
at most \(2^m\). For \(D\ge5\) this is strictly below the Schmidt rank
of every nonzero vector in the support of \(Z_t^{\otimes m}\).

The remaining logarithm in \eqref{eq:timing} has a specific origin.
The gain \(\gamma(Z_t)-1\) has order \(t^2\), by
Lemma~\ref{lem:gain}, the Lipschitz bound for \(\gamma\) and
\eqref{eq:distances}. At \(n\) of order \(t^{-2}\), the quantum score
\(\gamma(Z_t)^n\) in Appendix~\ref{app:activation} stays bounded,
whereas the upper estimate for the classical score grows as \(n^2\).
This explains the logarithmic loss in the sufficient condition. It
gives no lower bound on the cost of a different experiment.

For each fixed \(D\ge5\), does there exist a single slope \(B\)
satisfying Lemmas~\ref{lem:graph} and~\ref{lem:gain} and a constant
\(C\) such that
\[
 M(Z_t)\le C t^{-2}
\]
for every sufficiently small \(t>0\) for which
\eqref{eq:tworanks} holds at all powers? This would give the order of the first ordinary
violation for a family with a strict rank gap at every power.

\section*{AI statement}
GPT-6, Claude Opus~5.5 and Gemini Carbon assisted with the constructions,
proofs, exposition and review. The author takes full responsibility for all
mathematical results and the contents of this manuscript.

\appendix

\section{A causal model for perturbations of a finite ensemble}\label{app:causal}

A measurement can reveal its outcome in stages. At each stage the masses
already assigned to a history must split among its children, whatever
measurement comes next. Zhang and Cui \cite[Sec.~3, Eq.~(7)]{ZCdepth}
and Yu \cite[Sec.~3, Eq.~(3)]{YuSequential} give each history a convex
set of possible representations and use support functions to show that
\emph{every} member can be split at the next step. We construct such
sets for the finite ensembles below. The freedom to redistribute
weights between pairs of labels will make the splitting possible.

For a bipartite Hermitian operator $Y$ write
\[
 \mathcal B_Y(E)=\tr_A[(E\otimes I)Y],\qquad p_v=vv^* .
\]
The vector $v$ need not have unit norm. A refinement of a positive
operator $E$ is a finite list of positive operators $E_i$ summing to $E$.
We seek a finite list of Bob states and nonnegative masses on that list
representing $\mathcal B_Y(E)$. At a refinement, the masses must split pointwise
to represent all the $\mathcal B_Y(E_i)$. The split may depend on the history
and the current refinement. It must work independently of future
refinements. We allow unnormalized masses since we may start at an
arbitrary effect.

\begin{samepage}
\begin{lemma}\label{lem:causal}
Fix integers $k,b\ge 1$ and put ${D_B}=b^k$. Suppose
\[
 \Sigma=\mathbb E_l\,x_l\otimes p_{v_l},
\]
where $l$ has a finite probability law, $x_l$ are states on Alice's
space and $v_l$ are unit vectors in $\mathbb C^{D_B}$. Write
$q_l(e)=\tr(x_l e)$. Suppose $0<\lambda,\gamma\le 1$ and, for every
density matrix $e$ on Alice's space,
\begin{equation}\label{eq:causal-hyp}
 G(e):=\mathbb E_l\,q_l(e)^2p_{v_l}\succeq\lambda^k I,
 \qquad
 \Pr_l\{q_l(e)<\gamma^k\}\le(\lambda^2/16)^k.
\end{equation}
Set
\[
 c_0=\left(\frac{\lambda^5\gamma}{2^{18}b}\right)^2 .
\]
For any Hermitian $\Delta$ with $\|\Delta\|_F\le c_0^k$,
$Y=\Sigma+\Delta$ admits the representation above, starting at any
specified effect and valid through every finite depth. In particular,
if $\tr\Delta=0$ and the starting effect is $I$, the initial masses form
a probability distribution.
\end{lemma}
\end{samepage}

The ensemble may depend on $k$. Its size does not enter the estimate.
The lemma applies even when $Y$ is indefinite, since it only asserts
positivity and compatibility of the conditional operators.

\subsection{Representations that can be split}

For the proof of Lemma~\ref{lem:causal}, put
\[
 \mu=\lambda^k,\qquad
 \delta=c_0^{k/2},\qquad
 \kappa=\frac{\delta}{16{D_B}}.
\]
In particular $2^{18}{D_B}\delta\le\mu^5\gamma^k$. We work first with
positive operators $e$ of trace one. Multiplying the masses by the
original trace restores the general case.

To adjust Bob's conditional operator in any direction, enlarge the
label $l$ by an independent uniform index $j$ in an orthonormal basis
$(f_j)_{j=1}^{D_B}$ and an independent uniform fourth root of unity $\xi$.
For a tuple $u=(u_l)_l$ of vectors in $\mathbb C^{D_B}$, assign to this
label the positive operator and real weight
\begin{align}
 B_{lj\xi}&=p_{v_l+\delta\xi f_j},\notag\\
 a_{lj\xi}(e,u)&=q_l(e)+
    \frac{2{D_B}}{\delta}\operatorname{Re}(\bar\xi f_j^*u_l).
 \label{eq:causal-weight}
\end{align}
The phase averages of $\xi$ and $\xi^2$ vanish. Thus the correction
in \eqref{eq:causal-weight} pairs only with the terms linear in $\delta$
in $B_{lj\xi}$. Averaging also over $j$ gives
\[
 \mathbb E_{j,\xi}\,a_{lj\xi}(e,u)B_{lj\xi}
 =q_l(e)(p_{v_l}+\delta^2 I/{D_B})+u_lv_l^*+v_lu_l^* .
\]
Consequently the desired moment equation is
\begin{equation}\label{eq:causal-moment}
 \mathcal A(u):=\mathbb E_l(u_lv_l^*+v_lu_l^*)=R(e),
 \qquad
 R(e):=\mathcal B_\Delta(e)-\delta^2(\mathbb E_l q_l(e)) I/{D_B}.
\end{equation}
Here $R$ is real linear on Hermitian matrices. For any such $d$,
\[
 \|R(d)\|_F\le 2\delta^2\|d\|_F .
\]
Indeed, testing $\mathcal B_\Delta(d)$ against a Hermitian $H$ of unit
Hilbert--Schmidt norm gives $\tr((d\otimes H)\Delta)$, of modulus at
most $\|d\|_F\|\Delta\|_F$. The second term uses
$|q_l(d)|\le\|d\|_F$ and $\|I/{D_B}\|_F\le1$.

Choose a particular solution
\[
 L(e)=\tfrac12 R(e)G(e)^{-1},\qquad
 s_l(e)=q_l(e)^2 L(e)v_l .
\]
Indeed $\mathbb E_l s_l(e)v_l^*=L(e)G(e)=R(e)/2$. The square on
$q_l(e)$ will control derivatives even where an overlap vanishes.

The solution \(s_l(e)\) is nonlinear in \(e\), so the solutions at
the children need not average to the solution at the parent.
We may change this solution by a skew-Hermitian matrix on the labels.
For an independent copy $m$ of $l$ define
\[
 T(C)_l=\mathbb E_m C_{lm}v_m .
\]
If $C_{lm}=-\overline{C_{ml}}$, then $\mathcal A(T(C))=0$ by
interchanging $l$ and $m$. This works for any label probabilities.
Define
\begin{align}
 r_{lm}(e)&=\tr(x_l e x_m e)\bigl(1+\|e\|_F^2/32\bigr),\notag\\
 \mathcal U(e)&=\{s(e)+T(C): C^*=-C,\quad
                 |C_{lm}|\le\kappa r_{lm}(e)\}.
 \label{eq:causal-sets}
\end{align}
The first factor of $r_{lm}$ is
$\|\sqrt{x_l}\,e\sqrt{x_m}\|_F^2$. It is symmetric in $l,m$ and at
most $q_l(e)$ since $x_m\preceq I$ and $e^2\preceq e$. The second
factor gives the radii curvature even in directions where the first
factor is constant. The sets $\mathcal U(e)$ are nonempty,
compact and convex over the reals. For every $u\in\mathcal U(e)$,
\[
 \|u_l\|\le(\delta^2/\mu+2\kappa)q_l(e)
            \le\frac{\delta}{4{D_B}}q_l(e).
\]
Thus $a_{lj\xi}(e,u)\ge q_l(e)/2$.

For a refinement written in trace-one coordinates as
$e=\sum_i p_i e_i$ with $p_i>0$ and $\sum_i p_i=1$, our goal is
\begin{equation}\label{eq:causal-inclusion}
 \mathcal U(e)\ \subseteq\
 \left\{\sum_i p_i u_i : u_i\in\mathcal U(e_i)\right\}.
\end{equation}
This inclusion concerns the full tuples. It will preserve the
weights of each individual label, even if several labels give the
same Bob state. We prove it by showing that the support function of
$\mathcal U(e)$ in each fixed direction is convex in $e$.

\subsection{Redistributing corrections among pairs of labels}

The center $s(e)$ of the set in \eqref{eq:causal-sets} varies
nonlinearly with $e$, but its image under $\mathcal A$ is linear.
Hence its second derivative lies in the kernel of $\mathcal A$.
To absorb this derivative into the variation of the radii, we need
to represent kernel vectors by skew-Hermitian matrices whose entries
are small on pairs with little overlap.

Fix a density matrix $e$ and a Hermitian direction $d$ with
$\|d\|_F=1$. Write
\[
 A_l=\tr\bigl(x_l(e^2+d^2)\bigr),\qquad
 B_{lm}=\tr(x_l e x_m e)+\tr(x_l d x_m d).
\]
Then $0\le A_l\le2$ and $B_{lm}=B_{ml}\ge0$. Call a pair admissible if
$B_{lm}\ge\gamma^k A_l A_m/2$. For fixed $l$ with $A_l>0$,
\[
 \frac{B_{lm}}{A_l}
   =q_m\left(\frac{e x_l e+d x_l d}{A_l}\right).
\]
The argument is a density matrix. Since $A_m\le2$,
\eqref{eq:causal-hyp} bounds the probability of an inadmissible
partner $m$ by $(\lambda^2/16)^k$. If $A_l=0$, all partners are
admissible.

We claim that, whenever $\mathcal A(w)=0$ and
$\|w_l\|\le H A_l$ for every $l$, there exists $C$ with
\begin{equation}\label{eq:causal-kernel}
 C^*=-C,\qquad T(C)=w,\qquad
 |C_{lm}|\le16H\mu^{-2}\gamma^{-k}B_{lm}.
\end{equation}
First allow all pairs. Set
\[
 G_*=\mathbb E_l A_l p_{v_l},\qquad J=\mathbb E_l w_l v_l^* .
\]
Cauchy--Schwarz gives $q_l(e)^2\le\tr(x_l e^2)$, so
$G_*\succeq G(e)\succeq\mu I$. Also $J^*=-J$ and
$\|J\|_{\mathrm{op}}\le2H$. Define
\begin{align*}
 F_{lm}&=A_m v_m^*G_*^{-1}w_l,\\
 C^0_{lm}&=F_{lm}-\overline{F_{ml}}
      +A_l A_m v_m^*G_*^{-1}J^*G_*^{-1}v_l .
\end{align*}
This matrix is skew-Hermitian. In $T(C^0)_l$ the first term gives
$G_*G_*^{-1}w_l=w_l$. The second contributes
$-A_l J^*G_*^{-1}v_l$, canceled by the third. Thus $T(C^0)=w$, with
\[
 |C^0_{lm}|\le(2H/\mu+2H/\mu^2)A_l A_m
              \le 4H\mu^{-2}A_l A_m .
\]

Retain \(C^0_{lm}\) on admissible pairs and set all other entries to
zero. The retained coefficients have modulus at most
$8H\mu^{-2}\gamma^{-k}B_{lm}$. The discarded matrix is
skew-Hermitian by symmetry of the test. Its image under $T$ is
therefore another kernel vector, of norm at label $l$ at most
\[
 8H\mu^{-2} A_l(\lambda^2/16)^k\le H A_l/2 .
\]
Repeating with this residual halves the bound at every step. Summing
the retained matrices gives \eqref{eq:causal-kernel}.

\subsection{Convexity under refinement}

Take derivatives along a segment of density matrices in the unit
direction $d$, evaluating at $e$. In this paragraph the matrix norm
is the operator norm. The first two derivatives of $G$ have norm
at most $2$, since $|q_l(d)|\le1$. For $N=G^{-1}$ we have
\[
 N'=-NG'N,\qquad
 N''=2NG'NG'N-NG''N .
\]
Consequently $\|N'\|\le2/\mu^2$ and $\|N''\|\le10/\mu^3$.
Since $L=RN/2$, linearity of $R$ and the estimate following
\eqref{eq:causal-moment} give
\[
 \|L\|\le\delta^2/\mu,\qquad
 \|L'\|\le3\delta^2/\mu^2,\qquad
 \|L''\|\le14\delta^2/\mu^3 .
\]
For $q=q_l(e)$ and $q'=q_l(d)$ we have $q^2+(q')^2\le A_l$.
It follows that
\[
 s_l''=\bigl(2(q')^2 L+4qq'L'+q^2 L''\bigr)v_l,\qquad
 \|s_l''\|\le22\delta^2\mu^{-3} A_l .
\]
Here we used $2|qq'|\le A_l$. Differentiating
$\mathcal A(s(e))=R(e)$ twice yields $\mathcal A(s'')=0$.

For fixed $l,m$ put $b_z=\|\sqrt{x_l}\,z\sqrt{x_m}\|_F^2$
for $z=e,d$. The derivative of $b_e$ has modulus at most
$2\sqrt{b_e b_d}$ and its second derivative is $2b_d$.
The factor $1+\|e\|_F^2/32$ has first derivative of modulus at most
$1/16$ and second derivative $1/16$. Thus
\begin{align*}
 r_{lm}''(e)
 &\ge 2b_d+b_e/16-\tfrac14\sqrt{b_e b_d}\\
 &\ge (b_e+b_d)/32=B_{lm}/32 ,
\end{align*}
where $\sqrt{b_e b_d}/4\le b_e/32+b_d/2$.
By \eqref{eq:causal-kernel}, $s''=T(C)$ for a skew-Hermitian $C$ with
\[
 |C_{lm}|\le352\delta^2\mu^{-5}\gamma^{-k}B_{lm}
            \le \kappa r_{lm}''(e).
\]
The last inequality follows from $352\cdot512<2^{18}$ and
$2^{18}{D_B}\delta\le\mu^5\gamma^k$.

For any real linear functional $f$ on tuples let $h_f(e)$ be the
maximum of $f$ on $\mathcal U(e)$. Order the finite label set.
For $l\le m$, let $a_{lm}(f)$ be the maximum of $f(T(C))$ over
skew-Hermitian matrices supported on the pair $(l,m),(m,l)$ with
$|C_{lm}|\le1$. On the diagonal this permits imaginary entries.
These maxima are nonnegative and independent of $e$. The pairs
can be chosen independently in \eqref{eq:causal-sets}, giving
\[
 h_f(e)=f(s(e))+\kappa\sum_{l\le m}a_{lm}(f)r_{lm}(e).
\]
Since the individual pair sets are centrally symmetric, the bound on
the coefficients representing $s''$ implies
\[
 |f(s'')|\le\kappa\sum_{l\le m}a_{lm}(f)r_{lm}''(e).
\]
Thus $h_f''\ge0$. The inverse of $G$ remains bounded up to the
endpoints, so convexity holds on the closed segment. For
$e=\sum_i p_i e_i$ we obtain $h_f(e)\le\sum_i p_i h_f(e_i)$.
The right side is precisely the maximum of $f$ on the right side
of \eqref{eq:causal-inclusion}. Separation of compact convex sets
now proves the inclusion.

\subsection{Choosing the responses}

Start with a nonzero effect $E$, put $e=E/\tr E$, and choose any
$u\in\mathcal U(e)$. Give Bob the states $B_{lj\xi}/\tr B_{lj\xi}$
with masses
\[
 \Pr(l,j,\xi)\,(\tr E)\,a_{lj\xi}(e,u)\,\tr B_{lj\xi}.
\]
Here $\Pr(l,j,\xi)$ denotes the joint probability of the three
labels. Each $B_{lj\xi}$ has positive trace since $\delta<1$.
The weighted sum of these states is $\mathcal B_Y(E)$ by
\eqref{eq:causal-moment}.

When a split $E=\sum_i E_i$ is specified, assign zero masses to
zero children. For the rest set $p_i=\tr E_i/\tr E$ and
$e_i=E_i/\tr E_i$. By \eqref{eq:causal-inclusion} choose
$u_i\in\mathcal U(e_i)$ with $u=\sum_i p_i u_i$. For example,
the feasible list minimizing $\sum_i\|u_i\|^2$ in the Euclidean
tuple norm exists and is unique by compactness and strict convexity.
The linearity in \eqref{eq:causal-weight} gives, label by label,
\[
 a_{lj\xi}(e,u)=\sum_i p_i a_{lj\xi}(e_i,u_i).
\]
The child masses therefore sum to the parent mass. On positive mass
labels their ratios to the parent mass are the response probabilities.
On zero mass labels any probability law works, since all their child
masses vanish. A zero starting effect has the identically zero
representation.

Each child tuple lies in the set needed for its own future refinements.
Iteration thus works for every finite depth with the initial masses
unchanged. Their sum at $I$ is $\tr Y$, completing the proof of
Lemma~\ref{lem:causal}.\hfill$\square$

\section{A finite Bell test from realignment}\label{app:activation}

Kuprel \cite[Theorem A]{Kuprel} proved that a realignment norm
greater than one, even after filtering a block, implies an ordinary
Bell violation on finitely many copies. Yu \cite[Sec.~5]{YuTiming}
gave a quantitative binary test for a family of two-qutrit states.
Here we give a quantitative projective test in arbitrary equal local
dimensions. Each question is an orthonormal basis of the whole local
space. Each answer specifies one of its vectors.

\begin{proposition}\label{prop:activation}
Let \(Z\) be a state on \(\C^D\otimes\C^D\), and let \(R(Z)\) be its
coefficient matrix in local Hilbert--Schmidt orthonormal bases of
Hermitian matrices. Write \(\gamma=\|R(Z)\|_1\) for the sum of its
singular values. For every positive integer \(n\) satisfying
\[
                   \gamma^n>36 n^2D ,
\]
the state \(Z^{\otimes n}\) violates a finite Bell inequality with
rank-one projective measurements on both sides.
\end{proposition}

\begin{proof}
Write \(d=D^n\) and group the \(n\) copies at each laboratory.
The idea is to reconstruct the state in expectation from the two
answers. We will test the reconstruction against a linear functional
whose value on the state is \(\gamma^n\). For a local strategy the same
test reduces to a bound on the mean of a single matrix chosen by each
player.

\subsection*{A finite family of bases}
Fix an even integer \(r\ge 2\). For a basis \(U=(u_1,\ldots,u_d)\)
write \(P_{Ua}=u_a u_a^*\). We use a probability law on finitely many
bases for which the means of
\[
                    \sum_{a=1}^d P_{Ua}^{\otimes j},
                    \qquad 1\le j\le r ,
\]
agree with the Haar means. Indeed, the tuple of these matrices ranges
over a compact set in a finite-dimensional real vector space as \(U\)
ranges over the unitary group. Its convex hull is compact, so it
contains the Haar mean. A finite convex combination representing that
point gives the desired law.

Assign to outcome \(a\) the Hermitian matrix
\[
                          F_{Ua}=(d+1)P_{Ua}-I .
\]
For every Hermitian \(H\) on \(\C^d\) we have the rank-one
reconstruction formula of \cite[Eq.~(56)]{Scott},
\begin{equation}\label{eq:activation-reconstruct}
             \E_U\sum_{a=1}^d \tr(P_{Ua}H)F_{Ua}=H .
\end{equation}
To see this, let \(u\) be uniform on the complex unit sphere and let
\(p_u=uu^*\). Then
\[
             \E(p_u\otimes p_u)=\frac{I+\mathsf S}{d(d+1)},
\]
where \(\mathsf S\) interchanges the two factors. Indeed, represent
\(u=g/\|g\|\) using a vector \(g\) of independent standard complex
Gaussians with \(\E|g_i|^2=1\). Its direction and length are independent.
Pairing the two unbarred coordinates with the two barred coordinates
gives \(I+\mathsf S\) for the corresponding numerator moment, and
\(\E\|g\|^4=d(d+1)\). Each column of a Haar basis has the law of \(u\).
Contracting the second factor against \(H\) thus gives
\[
            \E_U\sum_a \tr(P_{Ua}H)P_{Ua}
                    =\frac{H+(\tr H) I}{d+1}
\]
for our finite law as well. Since the projectors sum to \(I\), this
proves \eqref{eq:activation-reconstruct}.

\subsection*{What a player can obtain by choosing a column}
For a deterministic answer \(f(U)\) put \(L_f=\E_U F_{U,f(U)}\).
We claim that every such rule satisfies
\begin{equation}\label{eq:activation-selection}
                           \|L_f\|_F\le 3r d^{1/r}.
\end{equation}
The trace of \(L_f\) is one. To bound its traceless part, fix a traceless
Hermitian \(X\) with \(\|X\|_F\le 1\) and let \(x_1,\ldots,x_d\) be its
eigenvalues. In the eigenbasis of \(X\) the variables \(|g_i|^2\) are
independent exponentials of mean one. For \(z\) near zero this gives
\[
 \E\exp(zg^*Xg)=\prod_i(1-zx_i)^{-1}
       =\exp\left(\sum_{j\ge 2}\frac{z^j}{j}\sum_i x_i^j\right).
\]
The linear term in the exponent vanishes by the trace condition.
For \(j\ge 2\) we have \(\sum_i |x_i|^j\le \sum_i x_i^2\le 1\).
Expanding the exponential and taking absolute values bounds each
coefficient by the corresponding coefficient of
\(\exp(\sum_{j\ge 1}z^j/j)=(1-z)^{-1}\).
In particular, since \(r\) is even, \(\E|g^*Xg|^r\le r!\).
Independence of the direction and length now yields
\[
 \E|u^*Xu|^r
    \le \frac{r!}{d(d+1)\cdots(d+r-1)}
    \le \left(\frac{r}{d}\right)^r .
\]
Here the denominator is \(\E\|g\|^{2r}\), obtained by expanding
\(\E\exp(z\|g\|^2)=(1-z)^{-d}\).

The maximum over columns may depend on the entire basis. We bound it
by a sum before using the finite moment identities.
\[
 \E_U \max_a |\tr(P_{Ua}X)|^r
 \le \E_U\sum_a |\tr(P_{Ua}X)|^r
 = d\,\E|u^*Xu|^r
 \le d\left(\frac{r}{d}\right)^r .
\]
The equality uses that the even power is a contraction of the matched
\(r\)-th tensor moment. Taking \(r\)-th roots bounds
\(\big|\tr(XL_f)\big|\) by \((d+1)d^{1/r}r/d\).
Taking the supremum over \(X\) bounds \(\|L_f-I/d\|_F\) by this same
quantity. Adding \(\|I/d\|_F=d^{-1/2}\) proves
\eqref{eq:activation-selection}.

\subsection*{The Bell functional}
Set \(\rho=Z^{\otimes n}\). In tensor product bases \(R(\rho)\)
is the Kronecker power of \(R(Z)\), so its singular values sum to
\(\gamma^n\). Choose a real singular value decomposition
\(R(\rho)=A\Sigma B^{\mathsf T}\), with \(A,B\) orthogonal, and define
the Hermitian matrix \(W\) by \(R(W)=AB^{\mathsf T}\). Then
\[
 \tr(W\rho)=\gamma^n,\qquad
 \big|\tr\big(W(X\otimes Y)\big)\big|\le \|X\|_F\|Y\|_F
\]
for Hermitian \(X,Y\). The inequality is Cauchy--Schwarz in the two
local coefficient spaces.

Draw \(U,V\) independently from the finite law above. For questions
\(U,V\) and answers \(a,b\) use the score
\[
                  S(U,V,a,b)=\tr\big(W(F_{Ua}\otimes F_{Vb})\big).
\]
For deterministic local answers \(f(U),h(V)\) the mean score equals
\(\tr\big(W(L_f\otimes L_h)\big)\) by independence. It is at most
\(9r^2 d^{2/r}\) by \eqref{eq:activation-selection}. Convexity gives
the same bound for every local behavior.

For the two projective measurements in bases \(U,V\), the mean of
\(F_{Ua}\otimes F_{Vb}\) under the quantum answer probabilities is,
after averaging over the questions,
\[
 \E_{U,V}\sum_{a,b}\tr\big(\rho(P_{Ua}\otimes P_{Vb})\big)
                     F_{Ua}\otimes F_{Vb}=\rho .
\]
This follows by applying \eqref{eq:activation-reconstruct} on each side
to the product terms in a Hermitian basis expansion of \(\rho\).
The mean score is therefore \(\gamma^n\), with every answer counted.
Taking \(r=2n\) gives the local bound \(9r^2 d^{2/r}=36n^2D\),
as claimed.
\end{proof}

\subsection*{Comparison with the two-qutrit bound}
Let \(P_+\) project onto
\(\sum_{i=0}^2 |ii\rangle/\sqrt3\), put
\(S_\pm=\tfrac13\sum_{i=0}^2 p_{|i,i\pm1\rangle}\) with indices modulo
three, and take the Horodecki state with \(\alpha=3+\varepsilon\) \cite[Eqs.~(4)--(5)]{HHH}
\[
 H_\varepsilon=\tfrac17\big(2P_++(3+\varepsilon)S_++(2-\varepsilon)S_-\big),\qquad 0<\varepsilon<1 .
\]
By \cite[Theorem 1]{YuSequential},
all finite depths are local through \(\lfloor 7/(25\varepsilon)\rfloor\) copies.
The upper bound \(M(H_\varepsilon)=O(\varepsilon^{-1}\log(1/\varepsilon))\) as \(\varepsilon\downarrow0\)
already follows from \cite[Eq.~(2)]{YuTiming}. Indeed, in the notation
of that paper, \(a=z=2/21\), \(b=(3+\varepsilon)/21\), \(c=(2-\varepsilon)/21\).
Put \(h=\sqrt{a^2+b^2+c^2-ab-bc-ca}\) and
\(\delta=z-(a+b+c-h)/3\). The sum of the singular values of the realignment matrix
(Section~\ref{sec:test}) is
\[
 \|R(H_\varepsilon)\|_1=1+6\delta
 =\frac{19+2\sqrt{1+3\varepsilon+3\varepsilon^2}}{21}=1+\varepsilon/7+O(\varepsilon^2).
\]
This follows from six singular values \(2/21\) and a circulant block
with first row \((2,3+\varepsilon,2-\varepsilon)/21\), up to permutations.
Proposition~\ref{prop:activation} gives the same upper order with
projective measurements. The term \(S_+\) puts \(|0,1\rangle\)
in the support, so the minimum Schmidt rank there is one.
\end{document}